\documentclass[11pt,reqno]{amsart}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{0000FF}
\definecolor{citeink}{HTML}{FF0000}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=citeink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand{\Fp}{\mathbb F}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Cq}{\mathcal C_Q}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\wirebudget}{\mathfrak b}
\title[Arithmetic Tensor Geometry and Cluster Algebras (II)]{Arithmetic Tensor Geometry and Cluster Algebras (II)\\
\texorpdfstring{\textemdash{} Another Proof of the Conjecture on\\Linear Independence of Cluster Monomials}{--- Another Proof of the Conjecture on Linear Independence of Cluster Monomials}}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{ink}{tangqy24@mails.tsinghua.edu.cn}}}
\date{December 17, 2026}
\hypersetup{pdftitle={Arithmetic Tensor Geometry and Cluster Algebras (II): Another Proof of the Conjecture on Linear Independence of Cluster Monomials},pdfauthor={Qiyue Tang}}
\begin{document}
\raggedbottom
\begin{abstract}
We give another proof of the Fomin--Zelevinsky conjecture on the
linear independence of cluster monomials, using a Cartier projection
in positive characteristic. Arithmetic tensor geometry gives a stable
four-point version of the separation.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Fomin and Zelevinsky introduced cluster algebras in their study of
total positivity and canonical bases \cite{FZI}. A cluster monomial
is a monomial with nonnegative exponents in the mutable variables of a
single cluster. By the Laurent phenomenon, it is Laurent in the
variables of every cluster. Fomin and Zelevinsky asked whether
monomials from different clusters can satisfy a linear relation over
the coefficient group ring. We use the normalized exchange convention for a coefficient semifield.
The question appeared in their CDM-03
notes and was restated in \emph{Cluster algebras IV}
\cite[Conjecture 7.2]{FZIV}.

\begin{conjecture}[{Fomin--Zelevinsky \cite[Conjecture 4.16]{FZCDM}}]\label{conj:li}
Let \(\mathcal A\) be a cluster algebra with a skew-symmetrizable
exchange matrix and coefficient semifield \(\mathbb P\).
Its distinct cluster monomials are linearly independent over
\(\mathbb Z\mathbb P\).
\end{conjecture}

The finite-type classification associates cluster variables with
almost positive roots \cite[Theorem 1.9]{FZII}. In this setting,
Fomin and Zelevinsky proved the conjecture by taking a bipartite
initial seed: distinct cluster monomials have distinct Laurent
terms of least total degree \cite[Theorem 11.2]{FZIV}.
In coefficient-free rank two, Sherman and Zelevinsky proved
independence in all types using the lowest terms in the Laurent
expansions, and constructed canonical bases in finite and affine
type \cite[Corollary 3.3 and Theorem 2.5]{SZ}. Lee, Li and Zelevinsky
constructed a greedy basis containing every cluster monomial for all
coefficient-free rank-two types \cite[Theorem 1.7]{LLZ}.

For skew-symmetric exchange matrices, Derksen, Weyman and
Zelevinsky used representations of quivers with potentials to
establish the required \(g\)-vector properties. These imply linear
independence for geometric coefficients when the extended exchange
matrix has full column rank \cite[Theorem 1.7 and Remark 1.8]{DWZ}.
Cerulli Irelli, Keller, Labardini-Fragoso and Plamondon removed
the rank and coefficient restrictions in the skew-symmetric case
\cite[Corollaries 3.4 and 5.3]{CIKLP}. Their cluster-category argument uses the proper
Laurent monomial property: the expansion of a cluster monomial
outside the chosen cluster contains only terms with a negative
exponent in some mutable variable. This prevents those expansions
from canceling a monomial of the chosen cluster.

Gross, Hacking, Keel and Kontsevich treated the skew-symmetrizable
geometric setting by identifying cluster monomials with distinct
theta functions indexed by integral points in the cluster chambers
\cite[Theorem 7.20]{GHKK}. Cao and Li obtained the proper Laurent
monomial property for general skew-symmetrizable cluster algebras
with arbitrary coefficients from Laurent positivity and denominator
vector positivity \cite[Proposition 6.7 and Remark 6.8]{CaoLi}.
Cao subsequently gave a proof for global monomials on positive spaces:
inclusion of the Newton polytopes of two global monomials in one chart
forces the monomials to be equal
\cite[Theorems 2.5 and 2.8]{Cao}.

\begin{theorem}\label{thm:main}
Let \(\mathcal A\) be a cluster algebra with an integral
skew-symmetrizable exchange matrix and coefficient semifield
\(\mathbb P\). Its distinct cluster monomials are linearly independent
over \(\mathbb Z\mathbb P\).
\end{theorem}

The proof takes the ratio of two coefficient multiples of cluster
monomials. The ratio and its reciprocal are Laurent in the two
respective charts. In positive characteristic, the Cartier projection
commutes with chart changes; it is the standard Frobenius splitting
of the Laurent charts \cite[Example 3.3 and Theorem 3.7]{BMRS}.
Applying the iterated projection to a power of the reciprocal
strictly contracts its Laurent support in the maximum norm. Reduction
at arbitrarily large primes then forces the integral constant
coefficient of the ratio to vanish.

Theorem~\ref{thm:moment} strengthens this separation when there are
no isolated mutable directions. A common four-point moment separates
any chosen term from linear combinations of its competitors, even
after sample deletion and tensor perturbations within the stated
budget. Section~\ref{sec:atg} derives the required estimate for
the two diagonals of a square from the spectral framework of
arithmetic tensor geometry \cite{ATG}.

\section{Laurent charts and Cartier separation}\label{sec:cartier}
Write \(\oplus\) for the addition in \(\mathbb P\). In a seed with
cluster variables \(x_i\), coefficients \(y_i\), and exchange matrix
\(B=(b_{ij})\), mutation at \(k\) replaces \(x_k\) by the variable
satisfying
\[
 x'_kx_k=\frac{y_k}{1\oplus y_k}\prod_i x_i^{[b_{ik}]_+}
       +\frac{1}{1\oplus y_k}\prod_i x_i^{[-b_{ik}]_+}.
\]
Here \([u]_+=\max(u,0)\). The addition between the two monomials is the addition in
the Laurent ring over the coefficient group ring. Each normalized
exchange coefficient belongs to the multiplicative group of \(\mathbb P\).

\begin{lemma}\label{lem:reduction}
Let \((p_\nu,M_\nu)\) be finitely many distinct pairs with
\(p_\nu\in\mathbb P\) and \(M_\nu\) a cluster monomial, and put
\(U_\nu=p_\nu M_\nu\). Choose a chart \(z\) containing \(M_0\)
and a chart \(z^{(\nu)}\) containing each \(M_\nu\).
With finitely many common frozen coordinates, the ratios
\(S_\nu=U_\nu/U_0\) and \(R_\nu=U_0/U_\nu\) are integral Laurent
polynomials in \(z\) and \(z^{(\nu)}\), respectively.
For \(\nu>0\), \(R_\nu\) is nonconstant. These properties and the
reciprocal identity persist modulo all sufficiently large primes.
\end{lemma}

\begin{proof}
Setting the initial mutable variables to \(1\) in positive rational
expressions and interpreting addition as \(\oplus\) sends every
cluster variable to \(1\), by the normalized exchange formula.
Equality of two such rational expressions implies equality under
this evaluation: cross multiplication gives an identity of
polynomials with coefficients in the positive group semiring, and
the denominators evaluate to elements of \(\mathbb P\).
Thus equality of \(U_\nu\) and \(U_0\) would force first
\(p_\nu=p_0\) and then \(M_\nu=M_0\).

Choose finite mutation paths between the charts. Let \(\Gamma\)
be the subgroup generated by the \(p_\nu\), the normalized exchange
coefficients on these paths, and the supports of the group-ring
coefficients of the Laurent expressions for the \(M_\nu\) in
\(z\) and \(M_0\) in \(z^{(\nu)}\).
The multiplicative group of a semifield is torsion-free: if
\(g^d=1\), multiplication by \(g\) fixes
\(1\oplus g\oplus\cdots\oplus g^{d-1}\), so \(g=1\).
Hence \(\Gamma\) is free abelian of finite rank, and a basis gives
the common frozen coordinates. The Laurent phenomenon
\cite[Theorem 3.1]{FZI} gives the Laurent expressions, since the denominator
of each ratio is a Laurent unit in its indicated chart.

If \(R_\nu\) were constant, then it and its reciprocal would be
integers. Both are positive when evaluated at \(1\) in all mutable
and frozen coordinates, by the positive rational exchange formulas.
The only possibility would be \(R_\nu=1\), which was excluded above.
For every odd prime the exchange numerators stay nonzero: each is a
sum of two monomials with coefficient \(1\), allowing coincident
monomials. Chart changes are therefore birational after reduction,
so the cleared exchange and reciprocal identities specialize.
A fixed nonzero coefficient
at a nonzero exponent of each \(R_\nu\) stays nonzero for all but
finitely many primes.
\end{proof}

Let \(z=(z_1,\ldots,z_r)\) denote all chart coordinates, including
frozen ones. Let \(k\) be a finite field and \(Q\) a power of \(|k|\).
The iterated standard Frobenius splitting
\(\Cq\) of a Laurent chart selects exponents divisible by \(Q\)
and divides them by \(Q\) \cite[Example 3.3 and Remark 3.4]{BMRS}.
In its rational function field, \(\Cq(F)=F_{\mathbf 0}\), where
\[
     F=\sum_{0\le\eta_i<Q}z^\eta F_\eta^Q .
\]
The residue monomials form a basis over \(k(z_1^Q,\ldots,z_r^Q)\)
by grouping polynomial exponents; for a fraction \(P/D\), use
\(PD^{Q-1}/D^Q\). The operator is
additive and satisfies \(\Cq(A^Q F)=A\Cq(F)\).

In a chart change \(z'_j=P/z_j\), with \(P\) a nonzero rational
function of the unchanged coordinates, a residue monomial with
\(\eta_j>0\) has \(z'_j\)-residue \(-\eta_j\bmod Q\), so it is
killed in both charts. The other residue monomials are unchanged.
Thus \(\Cq\) is chart-independent, as in the mutation compatibility
of \cite[proof of Theorem 3.7]{BMRS}. Write \(\CT\) for the
constant coefficient in all coordinates, including the frozen ones.

\begin{lemma}[Cartier separation]\label{lem:Cartier}
Suppose two Laurent charts are joined by a sequence of the
birational changes above. If \(S\) is Laurent in one and
\(R=1/S\) is Laurent and nonconstant in the other, then
\(\CT(S)=0\) in the chart of \(S\).
\end{lemma}
\begin{proof}
Choose \(Q\) larger than all coordinate magnitudes in the support
of \(S\). Then \(\Cq(S)=c=\CT(S)\), and
\[
                 \Cq(R^{Q-1})=R\,\Cq(S)=cR.
\]
Put \(d=\max\{\|\mu\|_\infty:\mu\in\operatorname{supp}R\}>0\).
In the Laurent chart of \(R\), the support of the left side has
coordinate magnitudes at most \(\lfloor (Q-1)d/Q\rfloor<d\).
If \(c\ne0\), the right side has an exponent of norm \(d\).
Therefore \(c=0\).
\end{proof}

For each \(\nu>0\), apply Lemma~\ref{lem:Cartier} modulo every
sufficiently large prime to the pair \((S_\nu,R_\nu)\). Thus \(\CT(S_\nu)\) is
an integer divisible by all sufficiently large primes, and it is
zero for every \(\nu>0\).

For a relation over the coefficient group ring, expand its
coefficients and combine equal pairs to write \(\sum_\nu n_\nu U_\nu=0\), with
\(n_\nu\in\mathbb Z\). If \(n_0\ne0\), divide by \(U_0\) and take
the constant coefficient in its chart to obtain \(n_0=0\).
This proves Theorem~\ref{thm:main}. The same vanishing gives the
proper Laurent monomial property: for a cluster monomial outside
a chart, divide by a proposed term \(pz^\alpha\), with \(p\in\mathbb P\)
and \(z^\alpha\) a monomial in that chart's mutable variables. Its integer coefficient is the constant term
of the ratio, hence zero.

\section{The square tensor estimate}\label{sec:atg}
The following conventions apply to any finite set of Euclidean terminals.
Let \(S\) be the vertices \(1,2,3,4\) of a unit square in cyclic
order. For \(\varnothing\ne I\subseteq S\), write \(\Delta(I)\) for half the
perimeter of its convex hull (the length for a segment and zero
for a point). For \(d\ge1\), let \(D_I(d)=\sum_{a=0}^{d-1}
\bigotimes_{i\in I}e_a\), with one-dimensional factors at the other
vertices. Products group all factors at each vertex. A restriction
applies one linear map to each grouped factor.

Over a field \(k\), define the budget \(\wirebudget_k(A)\) as the infimum,
over finite decompositions \(A=\sum_j A_j\), of
\[
                \sum_j\prod_\nu d_{j\nu}^{\Delta(I_{j\nu})/2},
\]
where \(A_j\) is a restriction of \(\bigotimes_\nu D_{I_{j\nu}}(d_{j\nu})\).
An empty product is allowed and an empty sum gives zero.
Concatenation gives subadditivity, and scaling by a nonzero scalar
preserves the budget because the scalar can be absorbed in one local
map. Any simple tensor has budget at most one. Put
\[
 Y_m=D_{\{1,3\}}(m)\otimes D_{\{2,4\}}(m),\qquad
 \rho=\sqrt{2}.
\]
All logarithms below are binary. Let \(\Pcal(A)\) be the supremum of
ordinary complex spectral values at the given placement, over the
compatible systems on the whole Euclidean plane of \cite{ATG}.
On a set of at least two terminals, an ordinary spectral point \(f\) preserves tensor products and direct
sums, takes the values \(0,1\) on zero and unit, and is monotone for
restrictions. An ordinary spectral value is \(H=a\log f\) for some
\(a>0\). At zero scale, or on a set with just one point, the
value is zero on every nonzero tensor and \(-\infty\) on the zero tensor.
Its pair distances are \(H(D_{\{p,q\}}(2))\); positions
at distance zero may be identified by grouping their tensor factors.
A compatible system assigns such values on every finite terminal set,
with Euclidean pair distances, agreeing under adjoining trivial
positions or restricting to a smaller set. The flat diagonal law
gives \(H(D_I(2))=\Delta(I)\) in these systems. Comparing the
alphabet size \(d^j\) to powers of two by coordinate restriction,
then dividing by \(j\), gives \(H(D_I(d))=\Delta(I)\log d\).
These compatible systems are nonempty: the rational ordinary
evaluations of a modular plane extend to complex ordinary
evaluations on every finite set by spectral scalar extension.
Each finite collection of compatibility conditions can be tested
on the union of its terminal sets; compactness of the product of
ordinary spectra gives simultaneous compatibility \cite{ATG}.
Set \(\Pcal(0)=-\infty\) and \(2^{-\infty}=0\). Thus
a spectral value is monotone under local maps, additive on tensor
products, and its exponential after division by \(\Delta(S)=2\)
is additive on direct sums with disjoint blocks at all vertices.
A direct sum maps
locally onto the sum; consequently
\begin{equation}\label{eq:subadd}
  2^{\Pcal(A+B)/2}\le 2^{\Pcal(A)/2}+2^{\Pcal(B)/2}.
\end{equation}
Gathering all four legs at the square centre and distributing them
over four wires shows that every tensor of format \(m^4\) has spectral
value at most \(2\rho\log m\), on every compatible plane.

\begin{lemma}[Pure divisibility comparison]\label{lem:pureprecision}
Let \(V\) be a fixed set of at least two points in the Euclidean plane. Let \(Y_N\)
be a product of pair wires on \(V\), with alphabet sizes \(d_{ab,N}\)
and \(\sum_{ab}\log d_{ab,N}=O(N)\). Let \(Z_N\) be integral and
congruent to \(Y_N\) modulo \(2^{k_N}\), with \(k_N/N\to\infty\).
If \(c_N\ge0\) bounds the spectral value of \(Z_N\) under every
nonexpansive placement in an ordinary spectral space, then
\[
 c_N\ \ge\ \sum_{ab}\|a-b\|\log d_{ab,N}-o(N).
\]
\end{lemma}

\begin{proof}
We use the theorem \emph{Euclidean flats for modular comparison}
of \cite{ATG}, with its dyadic comparison. Recall the relevant definition. For integral tensors
\(T,X\) on a fixed finite set, \(T\preceq_{\mathrm M}X\) when,
for every \(\varepsilon>0\) and positive integer \(c\), all sufficiently
large powers \(T^j\) are the sum of a restriction of at most
\(2^{\varepsilon j}\) direct copies of \(X^j\), an integral tensor
divisible by \(2^{cj}\), and an error of maximum entry norm at most
\(2^{-cj}\). The dyadic maps in the restriction must have numerator
magnitude and denominator at most \(2^{O(j)}\). Modular spectral
values are monotone for this comparison.

Write \(w_N=\sum_{ab}\|a-b\|\log d_{ab,N}\). If the asserted bound
fails, pass to a subsequence on which \(c_N/N\) and all
\(N^{-1}\log d_{ab,N}\) converge, say to \(c_*\) and \(r_{ab}\).
Then \(c_*<w_*:=\sum_{ab}\|a-b\|r_{ab}\). Choose a fixed
\(s\) strictly between these two limits. Choose \(\zeta>0\) small
and an integer \(h\) large. Define \(T\) to have
\(\lfloor h(r_{ab}-\zeta)_+\rfloor\) binary labels on each pair.
Define \(X\) to be the direct sum, over subsets \(I\) of \(V\) of
size at least two, of \(D_I(2^{\lceil sh/\Delta(I)\rceil})\).
For the modular value \(H_*\) of the given placement,
\[
 H_*(T)=\sum_{ab}\|a-b\|\lfloor h(r_{ab}-\zeta)_+\rfloor,
 \qquad H_*(X)\le sh+O_V(1).
\]
The sum bound uses the full-terminal binary selector and its
flat diagonal law \cite{ATG}. With the indicated choices
\(H_*(T)>H_*(X)\).

For an ordinary spectral point \(f\) on \(V\), put
\[
 t_f=\max_{I\subseteq V,\ |I|\ge2}
       \frac{\log f(D_I(2))}{\Delta(I)}.
\]
The full-set term is positive, and the pair terms show that the
spectral pseudometric of \(f\), rescaled by \(1/t_f\), makes its
terminal placement nonexpansive. Therefore
\(\log f(Z_N)\le t_fc_N\), whereas \(\log f(X)\ge sht_f\) by the
summand attaining the maximum. Write \(n=\lfloor N/h\rfloor\).
Projection to subsets of the pair alphabets restricts \(Y_N\)
to \(T^n\), by the fixed slack \(\zeta\). Applying the same
coordinate projections to \(Z_N\) gives an integral tensor \(A\).
For sufficiently large \(N\),
\[
      P:=T^n-A\in 2^{k_N}\mathbb Z\quad\text{entrywise},\qquad
      f(A)<f(X)^n\quad\text{for every }f .
\]

We show directly that these approximations give
\(T\preceq_{\mathrm M}X\). Fix \(\varepsilon,c\) as in its definition.
Choose a fixed \(\delta>0\) so small that \(C_T\delta<\varepsilon/4\),
where \(2^{C_T}\) is at least the number of coordinates of \(T\).
Choose one sufficiently large \(N\) along the subsequence so that
\(1/n<\varepsilon/8\) and \(\delta k_N>2cn\). Keep this block
fixed and let \(b\to\infty\). In \((A+P)^b\), terms using more
than \(\delta b\) copies of \(P\) are divisible by
\(2^{\lfloor2cnb\rfloor}\). In the other terms, each \(P\) is a sum
of at most \(2^{C_Tn}\) simple tensors, available from a unit
coordinate of \(X^n\). The ordinary comparison theorem (\emph{Spectral comparison and scalar
extension}) for the strict inequalities above gives restrictions of every
\(A^i\) from at most \(C\) copies of \(X^{ni}\), for a fixed \(C\)
depending on this block \cite{ATG}. If \(A=0\), use zero restrictions.
Use these restrictions only at one sufficiently large fixed
power and at its bounded remainders. Taking products realizes
\(A^i\) from \(O(2^{\varepsilon ni/8})\) copies with map entries
of magnitude \(2^{O(i+1)}\). Over the real numbers one can obtain
these maps by taking real parts of the complex restrictions:
expand each product of the local maps into real and imaginary
parts, at a constant factor in the number of copies.

Including the at most \(2^b\) choices of retained positions, the
number of copies is bounded by
\(O(2^{b+C_Tn\delta b+\varepsilon nb/8})\). Since the block is fixed,
all dimensions, entries of the maps, and numbers of products per
output coordinate are bounded by \(2^{O(b)}\). Rounding each final
map to a real dyadic map with \(O(b)\) fractional bits therefore
makes the additional maximum entry error at most \(2^{-2cnb}\).
For exponents \(j=nb+i\), \(0\le i<n\), tensor with \(T^i\);
these bounded powers are exactly obtainable from a bounded number
of copies of \(X^i\) by the same unit-coordinate expansions.
The divisibility is unchanged and the absolute error grows by
at most a fixed factor. The slack in copy count and error rates
gives the required comparison for every sufficiently large \(j\).
This proves \(T\preceq_{\mathrm M}X\), contrary to
\(H_*(T)>H_*(X)\).
\end{proof}

\begin{proposition}[Integral stability at the square]\label{prop:atg}
Let \(A,G,L\) be integer tensors of format \(m^4\), where
\(Y_m=A+2G+L\). Put
\(\alpha=\log(1+3\|L\|_F/m)\), and assume \(0\le\alpha<1/2\).
If \(h_2(x)=-x\log x-(1-x)\log(1-x)\), with \(0\log 0=0\), then
\[
    \Pcal(A)\ \ge\ 2\rho\log m-\frac{2h_2(\alpha)}{1-\alpha}.
\]
When \(A\equiv Y_m\pmod 2\), taking \(L=0\) gives
\(\Pcal(A)=2\rho\log m\), by the upper bound for tensors of format
\(m^4\).
\end{proposition}

\begin{proof}
We use the square specialization of the lattice argument in
\cite{ATG}, with the pure divisibility comparison just proved.
The remaining background results are the extension and compactness of
ordinary spectral spaces and the flat diagonal law.

We show why a fixed tensor \(T\) of value \(\Pcal(T)\le b\) on the
square has a uniform upper test. For any \(\delta>0\), adjoin
finitely many binary wires \(P\) at additional points so that the
value of \(T\otimes P\), under every nonexpansive map, is at most
\(b+w(P)+\delta\), where \(w(P)\) is their Euclidean cost. To see this,
choose a nested sequence of finite sets with dense union in the
plane, containing \(S\) and its centre. At stage \(j\) put \(j\)
binary wires on every pair. The value of \(T\) after any such map
is bounded by gathering at the image of the centre. Failure of a
test would force the value of \(T\) above \(b+\delta\), while the
total loss of value of the auxiliary wires stays bounded independently
of \(j\). Every fixed pair then loses \(O(j^{-1})\) in distance.
Passing to a pointed spectral ultralimit and completing gives an
isometric plane, retaining the bound \(H(T)\ge b+\delta\).
The flat diagonal law makes its evaluation a compatible ordinary
system, contradicting \(\Pcal(T)\le b\).
Tests for finitely many tensors can be multiplied: unused test
wires contribute at most their Euclidean cost.

Set \(w=2\rho\log m\) and \(d=w-\Pcal(A)\). Since
\(\|L\|_F<m\), at least one nonzero coordinate of \(Y_m\) is unaltered
by \(L\), and \(A\ne0\). Suppose
\(d>2h_2(\alpha)/(1-\alpha)\). Choose small positive \(l,u,\delta\),
where \(l>\alpha\), so \(l+u<1/2\) and for all \(p_L\le l\),
\(p_G\le u\), \(p_A=1-p_L-p_G\),
\begin{equation}\label{eq:entropy}
 -p_A d+2h(p_A,p_L,p_G)+3\delta<0.
\end{equation}
Here \(h(p)=-\sum_j p_j\log p_j\). Indeed at \(u=0,\ l=\alpha\)
the expression without \(\delta\) is bounded by
\(-(1-\alpha)d+2h_2(\alpha)<0\), since \(h_2\) is increasing
on \([0,1/2]\), and continuity gives the strict inequality in a
slightly larger compact set. Apply the upper tests to \(A,L,2G\)
using bounds \(w-d,w,w\), omitting zero summands, and use a separate
test \(P_0\) for the binary selector \(D_S(2)\), of value \(2\).
Adjoin the common test \(P\) and two copies of \(P_0\) to each tile.
The ideal tile consists exclusively of wires and has cost
\(w_*=w+w(P)+2w(P_0)\).

Write \(V\) for the resulting finite set of distinct points,
\(r=|V|\), and place one tile at each \(o\in\{1,\ldots,R\}^r\).
Use the linear map \(\pi(e_v)=v\), where \(e_v\) is the lattice
basis vector corresponding to \(v\). A wire with endpoints \(a,b\)
has ports at \(\pi(o+e_a),\pi(o+e_b)\).
For each wire type and each lattice position, join the two ports
arising from the corresponding adjacent tiles, or retain the
unused mate as an external leg when one neighboring tile is absent.
All joins are at a single point. Carry out this construction
in \(t=R^3\) independent parallel copies. Divide coordinates by \(R\)
and let \(N=tR^{r-1}\); the total number of tiles is \(RN\).

For a given wire type, each row of lattice points along \(e_a-e_b\)
forms a path. It terminates at two external legs, and the product
of its equality tensors is again a wire of the same dimension.
Signed permutations on the legs change each resulting wire by
local signed permutations, so these ideal boundary tensors are
equivalent under local maps to products of shared labels. There
are \(O(R^{r-1})\) paths per wire type in one copy. Each tile on
a path contributes displacement \(a-b\) before division by \(R\);
successive displacements are parallel and have the same sign.
Consequently the sum of boundary lengths for that wire type is
\(R^r\|a-b\|/R\) in each copy. The ideal boundary tensor
therefore has cost exactly \(Nw_*\) and \(O(N)\) label bits.

To make the errors sufficiently precise, orient each wire in a
direction of increasing projection onto one generic linear functional
on the plane. Each tile is then a map from one end of each of its
wires to the other, with \(\|Y_m\|_F^2=m^2\) possible input words
on its two original wires. There are no directed cycles in the
tile order: an input at the lower endpoint \(a\) of the wire of
a tile at \(o\) is connected to the upper endpoint \(b\) of the
tile at \(o+e_a-e_b\), whose centre has smaller projection.
Choose independent uniform signed permutations at every individual
wire end, separately for probes and original wires,
using the same choices for all its summands. For a matrix \(T\)
with \(n_{\mathrm{in}}\) input words, multiplication by the tensor
product of these input permutations gives an averaged Gram matrix
\((\|T\|_F^2/n_{\mathrm{in}})I\): the independent signs kill
off-diagonal entries and the permutations average the diagonal.
The output permutations preserve the norm. Conditional expectation
along the tile order then multiplies the squared Frobenius norm by this
ratio at each tile. Indeed, at each step the tile matrix acts on the
currently open wire indices that it consumes, tensored with the
identity on the other open indices. The probes have the same number of input words
and squared norm, so do not affect the ratio.

Put \(\varepsilon=\|L\|_F/m\) and expand every tile as
\((Y_m-L)+L\), with its probes. The sum of terms having more than
\(l RN\) copies of \(L\) has root mean square norm at most
\[
       2^{O(N)} \sum_{j>lRN}\binom{RN}{j}
              \varepsilon^j(1+\varepsilon)^{RN-j}
       \le 2^{O(N)}\bigl((1+3\varepsilon)2^{-l}\bigr)^{RN}.
\]
The first factor bounds the square root of the number of boundary
input words, and the second bound follows by inserting
\(2^{j-lRN}\) and summing the binomial expansion. With some choices
of the signed permutations this norm is less than one for large
\(R\), because \(l>\alpha\). The discarded sum is integral, so it
is exactly zero for those choices.

Next expand \(Y_m-L=A+2G\). Discarding terms with more than \(uRN\)
copies of \(2G\) changes the boundary tensor by a multiple of
\(2^{\lfloor uRN\rfloor}\). Thus the retained tensor is congruent to
the ideal with \(\omega(N)\) bits of precision.

For the upper bound first use the coordinates before the
division by \(R\). At each lattice centre fix the three summand
counts among its \(t\) tiles. For relative counts \(p\), the number of placements is
at most \(2^{t h(p)}\) by the multinomial formula applied to
\((p_A+p_L+p_G)^t\). The shared label on the four square vertices selects one of
the \(M\) possible orders of the prescribed factors by local
permutations of tile factors on the four legs, followed by the
chosen signed permutations. The probes remain the same in all terms, so they can be factored out
after the chosen local signed permutations. Put \(a=t^{-1}\log M\)
and \(J=D_S(2)\). The \(M\)-label selector has value \(taH(J)\).
Since \(a\le h(p)<2\), the selector and its two probes have value
at most
\[
 t\bigl(aH(J\otimes P_0)+(2-a)H(P_0)\bigr)
 \le t\bigl(2w(P_0)+(2+\delta)h(p)\bigr).
\]
The \(P\)-tests contribute at most \(t(w+w(P)-p_A d+\delta)\),
giving the total bound \(t(w_* -p_A d+2h(p)+3\delta)\).
Uniform upper bounds add along the network: a nonexpansive map on
the terminals extends over the interior in a complete geodesic CAT(0)
spectral extension (\emph{Spectral geometry} and
\emph{Squared midpoint inequality} of \cite{ATG}) by the
Kirszbraun extension theorem \cite[Theorem 5.4]{AKP};
contractions are at single points. The averaged frequencies
satisfy the two cutoffs in \eqref{eq:entropy}. Concavity of \(h\)
and division of the spectral scale by \(R\) give the bound
\(N(w_*-\eta)\) for some fixed \(\eta>0\).

The external legs lie in a bounded set independent of \(R\).
Transport them to a finite mesh of sufficiently small fixed spacing.
Each transfer is a wire costing its displacement times the number of
carried bits.
The number of bits is \(O(N)\), so both the added cost and the
change of ideal wire cost are at most \(\eta N/4\), by choosing
the mesh fine enough. The transfers preserve all tensor coordinates
and hence the congruence. At one endpoint of each ideal path undo its signed
permutation by applying the same inverse integral signed permutation
to both tensors. A wire whose endpoints
lie at one mesh point can be pinned to a matching coordinate by one
local restriction on both tensors; it has zero Euclidean cost. There are at most
\((t+1)^{3R^r}\) count vectors. A selector for their sum can be
distributed on a fixed spanning tree of the mesh at cost
\(O(R^r\log(t+1))=o(N)\). Hence the retained tensor has uniform
bound below the cost of the ideal product of wires by a positive
multiple of \(N\). This contradicts Lemma~\ref{lem:pureprecision},
proving the assertion.
\end{proof}

\begin{proposition}\label{prop:budget}
For every finite field \(k\) of characteristic two,
\(\wirebudget_k(Y_m)=m^\rho\).
\end{proposition}
\begin{proof}
The indicated two wires give the upper bound.
Let \(k=\Fp_2[X]/(f)\), \(\deg f=e\), and take any finite
decomposition of budget \(B\) over \(k\). Lift the four local maps
of each term to integral polynomial matrices of degree at most \(e-1\).
The resulting polynomial tensor \(Z(X)\) has coordinate degree at
most \(4(e-1)\) and reduces to \(Y_m\) in \(k\). For each
\(x\in\mathbb C\), the spectral laws and \eqref{eq:subadd} give
\(2^{\Pcal(Z(x))/2}\le B\).
Let \(\pi_0\) denote constant-coordinate projection in the power
basis of \(k\) and let \(\widetilde\pi\) take the constant coefficient
of the remainder modulo a monic integral lift of \(f\). Reduction
of \(\widetilde\pi\) agrees with \(\pi_0\). The tensor
\(D_t=\widetilde\pi(Z(X)^{\otimes t})\) is integral and congruent
to \(Y_m^{\otimes t}=Y_{m^t}\) after regrouping. Since its
coordinate polynomials have degree at most \(4(e-1)t\), polynomial
interpolation expresses \(D_t\) as a linear combination of
\(4(e-1)t+1\) evaluations. Nonzero scalar multiples preserve
spectral value, and each evaluated tensor power has exponential
value at most \(B^t\). By Proposition~\ref{prop:atg} with \(L=0\),
\[
             (m^\rho)^t\le 2^{\Pcal(D_t)/2}
                        \le (4(e-1)t+1)B^t .
\]
Take \(t\)-th roots and let \(t\) increase. The infimum over all
decompositions proves the result.
\end{proof}

\section{A common finite-field moment}\label{sec:moment}
Let \(S_0=1,S_1,\ldots,S_s\) be Laurent polynomials in \(r\ge1\)
variables over \(\Fp_2\) with \(\CT(S_\nu)=0\) for \(\nu>0\).
For the cluster application take the reductions of the integral
ratios of Section~\ref{sec:cartier}. Suppose the initial exchange
matrix has no zero column. Skew-symmetrizability makes a zero
column equivalent to a zero row, and mutation preserves isolation
in both directions by involutivity. Thus each exchange numerator
has distinct mutable exponent vectors and is nonzero modulo two. This ensures that the ratios
can also be read in the original charts after reduction.
Write
\(S_\nu=\sum_\gamma c_{\nu\gamma}z^\gamma\) and let
\(\mathcal B\) be the union of their nonzero support exponents, of
size \(b\). We may prescribe any finite list of nonzero polynomials
that must stay nonzero at samples; for cluster ratios these include the
numerators and denominators of all coordinates required in the chosen
mutation paths in the initial chart.

Choose an integer \(\mathsf B\) so that
\(a=(1,\mathsf B,\ldots,\mathsf B^{r-1})\) is injective on
\(\mathcal B\cup\{0\}\) under \(\gamma\mapsto a\cdot\gamma\), and
on the support of each prescribed polynomial. A violated condition
would make \(\mathsf B\) a root of one of finitely many nonzero
integer polynomials. Thus the substitution
\(\iota(u)=(u^{a_1},\ldots,u^{a_r})\) takes each prescribed
polynomial to a nonzero Laurent polynomial in \(u\).
The total number of excluded nonzero values of \(u\) is at most
a fixed number \(D\), the sum of the degrees after monomial denominators
are cleared. Put
\[
 n_\beta=a\cdot\beta,\qquad
 C>\max_{\gamma,\beta\in\mathcal B\cup\{0\}}|n_\gamma-n_\beta|,\qquad
 m=\lfloor Q^{1/5}\rfloor ,
\]
with \(C\) a fixed positive integer and \(Q\) tending to infinity
through powers of two. We use \(k=\Fp_Q\); in particular \(m^3=o(Q)\).

Choose the following tensors over \(k\). For \(a',b',c',d'\) all
distinct, with \(a',b'\) and \(c',d'\) adjacent pairs, put
\[
 T_{a'b'\mid c'd'}=\sum_{h=0}^{2m-1}
       u_h^{(a')}\otimes v_h^{(b')}\otimes A_h^{(c'd')},
\]
where \(u_h,v_h\in k^m\) and \(A_h\) is an \(m\times m\) matrix;
the superscripts specify positions. It is a restriction of
\(D_{\{a',b',c'\}}(2m)\otimes D_{\{c',d'\}}(m)\):
at \(a',b'\) read \(u_h,v_h\); at \(c'\) send \((h,j)\) to
\(A_he_j\); at \(d'\) retain \(e_j\). Since a triangle of square
vertices has half-perimeter \(1+1/\sqrt 2\), we have
\[
 \wirebudget_k(T_{a'b'\mid c'd'})<2m^\kappa,\qquad
                         \kappa=1+\frac{1}{2\sqrt 2}<\rho .
\]
For each \(\beta\in\mathcal B\) take independently chosen tensors
\(W_\beta=T_{12\mid34}^{(\beta)}+T_{14\mid23}^{(\beta)}\),
of budget \(<4m^\kappa\).

\begin{lemma}[Simultaneous coefficient extraction]\label{lem:modes}
There is a weight \(G(u)\in(k^m)^{\otimes4}\), of tensor rank at most one for each
\(u\ne0\), for which
\[
 \sum_{u\in k^\times} S_\nu(\iota(u))G(u)
       =c_{\nu 0}Y_m+\sum_{\beta\in\mathcal B}c_{\nu\beta}W_\beta .
\]
The construction uses the same \(G\) for all \(S_\nu\).
\end{lemma}
\begin{proof}
Construct four vector Laurent polynomials for each mode.
At mode 0 use
\[
 F_1=\sum_i e_i u^i,\quad F_2=\sum_j e_j u^{mj},\quad
 F_3=\sum_i e_i u^{-i},\quad F_4=\sum_j e_j u^{-mj}
\]
with each index between \(0\) and \(m-1\).
The constant term of their product, in the four separate legs,
is \(Y_m\), by uniqueness of the two base-\(m\) digits.
For a tensor \(T_{a'b'\mid c'd'}\), put \(n=2m\). The other kind
of mode uses the following factors:
\[
 \sum_{i<n} u_i u^i,\qquad
 \sum_{i'<n}v_{i'}u^{ni'},\qquad
 \sum_{h<n,\,j'<m}(A_he_{j'})u^{-(1+n)h-n^2j'},\qquad
 \sum_{j<m}e_j u^{n^2j}.
\]
Their constant term is \(T_{a'b'\mid c'd'}\): the equality
\(i+ni'+n^2j=h+nh+n^2j'\) requires \(i=i'=h\) and \(j=j'\).
The variables in these sums are the scalar parameter \(u\)
and the indexed vectors \(u_i\). Label the modes
\(t=0,\ldots,L_0-1\) with \(L_0=1+2b\), and attach the frequency
\(\beta_t\) to each, with \(\beta_0=0\).
Let \(F_{j,t}\) be the factor at position \(j\) of mode \(t\).
Take
\[
 \tau=(1,L_0,L_0^2,-1-L_0-L_0^2),\qquad R_0=16m^3+1.
\]
Define
\[
 G(u)=\bigotimes_{j=1}^4
     \left(\sum_t u^{CR_0\tau_jt-{\bf1}_{j=1}n_{\beta_t}}\,
                                           F_{j,t}(u^C)\right).
\]
In expanding \(S_\nu(\iota(u))G(u)\), any total exponent is
\[
                 n_\gamma-n_{\beta_{t_1}}+
                 C\left(R_0\sum_j\tau_jt_j+f\right),\qquad |f|<R_0 .
\]
Since \(L_0,C\) are fixed and \(m^3=o(Q)\), its absolute value
is \(<Q-1\) for sufficiently large \(Q\). Summation over
\(k^\times\) retains only zero exponents: if an exponent is
nonzero in this interval, some element of the cyclic group
\(k^\times\) has nontrivial power at that exponent; multiplication
by it shows that the sum is zero. For exponent zero the sum is
\(Q-1=1\) in \(k\).
If the exponent vanishes, reducing modulo \(C\) and using the
choice of \(C\) gives \(n_\gamma=n_{\beta_{t_1}}\), hence
\(\gamma=\beta_{t_1}\). Reduction of the parenthesis modulo
\(R_0\) gives \(f=0\), so \(\sum_j\tau_jt_j=0\). For \(L_0>1\)
this base-\(L_0\) identity requires the four modes to agree.
For \(L_0=1\) there is only mode 0. The indicated constant terms
now give the formula.
\end{proof}

\begin{theorem}[Stable separation]\label{thm:moment}
Let \(\Omega\) be any subset of the usable parameters, and put
\(d_\Omega=|k^\times\setminus\Omega|\). Define
\(\Phi_\Omega(S)=\sum_{u\in\Omega}S(\iota(u))G(u)\).
For any \(\lambda_\nu\in k\) put
\(\Theta=\Phi_\Omega(1)+\sum_{\nu>0}\lambda_\nu\Phi_\Omega(S_\nu)\).
Then for every error tensor \(E\) over \(k\),
\begin{equation}\label{eq:robust}
  \wirebudget_k(\Theta+E)\ge
           m^\rho-4b\,m^\kappa-d_\Omega-\wirebudget_k(E).
\end{equation}

If \(d_\Omega+\wirebudget_k(E)=O(m^{\rho-\epsilon})\) for a fixed
\(\epsilon>0\), first project the coordinates of \(\Theta+E\)
onto the constant coordinate in any fixed standard power basis
of \(k/\Fp_2\). Flip \(o(m^2)\) bits of this readout. For any
integral lift \(A\) of the resulting bits,
\begin{equation}\label{eq:binary}
                 2^{\Pcal(A)/2}\ge(1-o(1))m^\rho .
\end{equation}
\end{theorem}
\begin{proof}
Because \(\CT(S_\nu)=0\) for \(\nu>0\), the complete moments
combine to \(Y_m+\sum_{\beta\in\mathcal B}c_\beta W_\beta\) with
\(c_\beta=\sum_{\nu>0}\lambda_\nu c_{\nu\beta}\). Omission of
one point removes one scalar multiple of a simple tensor, irrespective
of the number of competitor functions. Thus
\(Y_m=(\Theta+E)+Z\), with
\[
 \wirebudget_k(Z)\le4b\,m^\kappa+d_\Omega+\wirebudget_k(E).
\]
Subadditivity and Proposition~\ref{prop:budget} give
\eqref{eq:robust}. Altering a scalar read at one retained point
also contributes one simple tensor, at most one more unit of budget.

For the readout, choose a decomposition of \(Z\) whose budget is at most
the displayed bound plus one. Lift its local matrices
polynomially as in Proposition~\ref{prop:budget}, with no
tensor powers, and apply the integral remainder projection.
The resulting integral tensor \(Z_*\) reduces to the chosen
power-basis coordinate of \(Z\). The same interpolation yields
\[
  2^{\Pcal(Z_*)/2}\le(4(e-1)+1)
    (4b\,m^\kappa+d_\Omega+\wirebudget_k(E)+1)=o(m^\rho),
 \qquad e=[k:\Fp_2]=O(\log m).
\]
Let \(L\) have entry \(1\) at each flipped position and zero
elsewhere. Then \(\|L\|_F=o(m)\) and \(Y_m-(A+Z_*)-L\)
is even entrywise, since the coordinate projection fixes \(0\)
and \(1\). Proposition~\ref{prop:atg} gives
\(2^{\Pcal(A+Z_*)/2}\ge(1-o(1))m^\rho\) because
\(\alpha=\log(1+3\|L\|_F/m)\to0\).
Subtract the estimate for \(Z_*\) using \eqref{eq:subadd}.
\end{proof}

Applied to Lemma~\ref{lem:reduction}, the prescribed polynomials
can be taken from the finitely many mutation charts needed to
evaluate all the ratios. This gives stable separation for the ratios
of cluster monomials. If only unavoidable excluded points
are discarded, \(d_\Omega\le D\) is bounded and the first lower bound
is positive for all sufficiently large \(Q\), with \(E=0\).
The same contradiction now persists under the sampling and error
bounds above.
Divide an integer relation by the common power of two and choose
\(U_0\) with odd coefficient. Reducing modulo two and dividing
by \(U_0\) gives \(1+\sum_{\nu>0}\lambda_\nu S_\nu=0\).
Its image under the \(k\)-linear map \(\Phi_\Omega\) would violate
\eqref{eq:robust}.

\section{High-rank competitors}
The budget bound does not require a flattening of small rank. The
following construction shows that ordinary cuts can all be full, even
though the competitors have the lower budget in
Theorem~\ref{thm:moment}.

\begin{proposition}\label{prop:rank}
The mode parameters can be chosen so that every actual competitor
\(\sum_\beta c_{\nu\beta}W_\beta\) with
\((c_{\nu\beta})_{\beta\in\mathcal B}\ne0\) has every entry nonzero
and has maximal rank on every bipartite cut.
Every nonzero coefficient vector \((a_\beta)_{\beta\in\mathcal B}\)
over \(k\) yields a tensor \(\sum_\beta a_\beta W_\beta\) whose
contraction against two nonzero covectors on any two different
positions has rank \(m-O(\sqrt m)\) or greater.

Furthermore, fix \(j_0=o(m)\). The parameters may simultaneously
be chosen so that subtraction of any sum of at most \(j_0\)
products of two matrices, each product using any pairing
of the four legs, leaves all three \(2\)-by-\(2\) flattenings of
every such combination of rank at least \(m^2-o(m^2)\).
\end{proposition}
\begin{proof}
If \(b=0\) all assertions are vacuous. In every mode choose
\(u_h,v_h\) to be Vandermonde columns at \(2m\) distinct nonzero
parameters of \(k\), with coordinates \(1,\xi,\ldots,\xi^{m-1}\).
Any \(m\) of the columns form a basis; every coordinate is nonzero.
Choose all \(A_h\) independently and uniformly at random.
For a fixed coefficient vector choose a frequency with \(a_\beta\ne0\);
conditionally on all other frequencies the matrices of that frequency
remain independent uniform variables and their common nonzero scalar
factor can be absorbed.

For a fixed entry the polynomial in matrix entries is a nonzero
linear form plus a possible constant, since the chosen \(u_h,v_h\)
have no zero coordinates. For each bipartition into two pairs,
at least one of the two tensor modes has both of its pairs split
across the cut. By taking the first \(m\) matrices of that mode
to be identity matrices and setting the remaining matrices and all
other modes to zero, its flattening is a permutation of a
Kronecker product of an invertible matrix with the identity.
Indeed the tensor \(\sum_{h<m}u_hv_h^{\mathsf T}\) is a product
of the two invertible basis matrices. The determinant of the
flattening is therefore a nonzero polynomial of total degree
at most \(m^2\): the fixed contributions from other frequencies
leave its top homogeneous part unchanged. A one-leg flattening has full rank whenever a
two-leg flattening does: a nonzero annihilator of the first
would give a left or right null vector of the second.
By the Schwartz--Zippel bound \cite{Schwartz,Zippel}, each of the
\(m^4\) entry tests fails with probability at most \(1/Q\), and
each of the three determinant tests fails with probability at most
\(m^2/Q\). Over the finitely many actual competitors the total failure
probability is \(O_s(m^4/Q)=o(1)\).

For a fixed pair of covectors on different legs, one mode puts them
in different pairs of its tensor. With possible transpositions and
interchange of \(u\) and \(v\), the contracted matrix in that mode
has form
\[
             \sum_h \langle v_h,x\rangle\,u_h (A_h y)^{\mathsf T}.
\]
At most \(m-1\) of the displayed scalars vanish; otherwise \(x\)
would annihilate a basis. The other \(u_h\) span \(k^m\).
Since \(y\ne0\), the vectors \(A_h y\) are independent and
uniform, so the contraction is uniform on all matrices, also after
adding the fixed other terms. A uniform matrix has defect at least
\(d\) with probability at most \(4Q^{-d^2}\). Indeed the number
of \(d\)-dimensional subspaces is
\(\prod_{i=0}^{d-1}(Q^m-Q^i)/(Q^d-Q^i)\le 4Q^{d(m-d)}\),
and any one such subspace is killed with probability \(Q^{-md}\).
The product bound follows from
\(\prod_{i\ge1}(1-2^{-i})>1/4\), since its first two factors
multiply to \(3/8\) and the remaining factors multiply to at least
\(1-\sum_{i\ge3}2^{-i}=3/4\).
The union bound over at most \(6Q^{2m+b}\) choices and
\(d=\lceil\sqrt{2m+b+3}\rceil\) gives failure probability at
most \(24Q^{-3}\).

For the last claim fix a flattening and a proposed correction.
Choose a mode that splits both of its pairs across this cut.
Freeze all variables except its first \(m\) matrices at one frequency
with nonzero scalar. Use the two Vandermonde bases on the \(a',b'\)
legs, which occur on opposite sides of the cut, and permute row and
column order. The corrected flattening has the distribution of
\(M+\operatorname{diag}(B_1,\ldots,B_m)\) where \(M\) is fixed
and the \(B_i\) are independently uniform \(m\)-by-\(m\) matrices.
This follows by sending \(u_h,v_h\) to the corresponding coordinate
vectors, so that each free \(A_h\) supplies exactly one diagonal
block (or its transpose).
Process the diagonal blocks in order. In the current block choose
an invertible square minor of its rank, use its rows and columns
as pivots, and discard the other rows and columns of that block.
The rank of the original matrix is at least the sum of the pivot
ranks: restriction cannot increase rank, and Schur complementation
is an invertible block elimination across the pivots.
After each elimination the next unrevealed diagonal block is again
uniform plus a fixed translation conditionally on the previous
blocks. This is because the off-diagonal blocks are initially fixed,
and every Schur update depends only on the exposed pivots and the
off-diagonal blocks. If \(d_i\) denotes the defect in the block
revealed at step \(i\), for a fixed sequence of defects the
probability is at most \(4^mQ^{-\sum_i d_i^2}\).
Hence the probability of total rank smaller than \(m^2-r_0\)
is at most \((4(m+1))^m Q^{-r_0^2/m}\), by
\(\sum_i d_i^2\ge(\sum_i d_i)^2/m\).

Each correcting product has three possible pairings and at most
\(Q^{2m^2}\) choices for the two matrices. Padding by zero products
gives at most \((3Q^{2m^2})^{j_0}\) corrections. Use a union
bound also over the three cuts and the at most \(Q^b\) coefficient
vectors, with \(r_0=\lceil 3\sqrt{j_0+1}\,m^{3/2}\rceil\).
Then \(r_0=o(m^2)\), and
\[
 3Q^b(3Q^{2m^2})^{j_0}(4(m+1))^mQ^{-r_0^2/m}=o(1),
\]
since \(r_0^2/m\ge9(j_0+1)m^2\) and \(\log_Q(m+1)=O(1)\).
All three desired events thus hold simultaneously for sufficiently
large \(Q\).
\end{proof}


\begin{thebibliography}{99}
\bibitem{AKP}
S.~Alexander, V.~Kapovitch, and A.~Petrunin,
Alexandrov meets Kirszbraun, \arxivref{1012.5636}.
\bibitem{BMRS}
A.~Benito, G.~Muller, J.~Rajchgot, and K.~E.~Smith,
Singularities of locally acyclic cluster algebras,
\emph{Algebra Number Theory} \textbf{9} (2015), 913--936.
\arxivref{1404.4399}.
\bibitem{Cao}
P.~Cao, Linear independence of global monomials on positive spaces,
\arxivref{2608.30907}.
\bibitem{CaoLi}
P.~Cao and F.~Li, The enough \(g\)-pairs property and denominator
vectors of cluster algebras, \emph{Math. Ann.} \textbf{377} (2020),
1547--1572. \arxivref{1803.05281}.
\bibitem{CIKLP}
G.~Cerulli Irelli, B.~Keller, D.~Labardini-Fragoso, and P.-G.~Plamondon,
Linear independence of cluster monomials for skew-symmetric cluster algebras,
\emph{Compos. Math.} \textbf{149} (2013), 1753--1764.
\arxivref{1203.1307}.
\bibitem{DWZ}
H.~Derksen, J.~Weyman, and A.~Zelevinsky,
Quivers with potentials and their representations II:
Applications to cluster algebras,
\emph{J. Amer. Math. Soc.} \textbf{23} (2010), 749--790.
\arxivref{0904.0676}.
\bibitem{FZI}
S.~Fomin and A.~Zelevinsky, Cluster algebras I: Foundations,
\emph{J. Amer. Math. Soc.} \textbf{15} (2002), 497--529.
\arxivref{math/0104151}.
\bibitem{FZII}
S.~Fomin and A.~Zelevinsky, Cluster algebras II: Finite type classification,
\emph{Invent. Math.} \textbf{154} (2003), 63--121.
\arxivref{math/0208229}.
\bibitem{FZCDM}
S.~Fomin and A.~Zelevinsky, Cluster algebras: Notes for the CDM-03
conference, \emph{Current Developments in Mathematics 2003},
International Press, 1--34. \arxivref{math/0311493}.
\bibitem{FZIV}
S.~Fomin and A.~Zelevinsky, Cluster algebras IV: Coefficients,
\emph{Compos. Math.} \textbf{143} (2007), 112--164.
\arxivref{math/0602259}.
\bibitem{GHKK}
M.~Gross, P.~Hacking, S.~Keel, and M.~Kontsevich,
Canonical bases for cluster algebras,
\emph{J. Amer. Math. Soc.} \textbf{31} (2018), 497--608.
\arxivref{1411.1394}.
\bibitem{LLZ}
K.~Lee, L.~Li, and A.~Zelevinsky, Greedy elements in rank 2 cluster
algebras, \emph{Selecta Math. (N.S.)} \textbf{20} (2014), 57--82.
\arxivref{1208.2391}.
\bibitem{Schwartz}
J.~T.~Schwartz, Fast probabilistic algorithms for verification of
polynomial identities, \emph{J. ACM} \textbf{27} (1980), 701--717.
\href{https://doi.org/10.1145/322217.322225}{DOI:10.1145/322217.322225}.
\bibitem{SZ}
P.~Sherman and A.~Zelevinsky, Positivity and canonical bases in rank 2
cluster algebras of finite and affine types,
\emph{Mosc. Math. J.} \textbf{4} (2004), 947--974.
\arxivref{math/0307082}.
\bibitem{Zippel}
R.~Zippel, Probabilistic algorithms for sparse polynomials,
in \emph{Symbolic and Algebraic Computation (EUROSAM 1979)},
Lecture Notes in Comput. Sci. \textbf{72}, Springer, 1979, 216--226.
\href{https://doi.org/10.1007/3-540-09519-5_73}{DOI:10.1007/3-540-09519-5\_73}.
\bibitem{ATG}
OpenAI, Arithmetic tensor geometry, preprint, December 2026.
\href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{Source and manuscript}.
\end{thebibliography}
\end{document}